\documentclass[11pt]{amsart}
\usepackage[hmargin=1.14in,vmargin=1.04in]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\BB}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\PP}{\mathcal P}

\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\one}{\mathbf1}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\cl}[1]{\overline{#1}}
\title[Limits of matchings circuits]{Limits of matchings circuits: factor-critical quotients and the sharp cost of unit ports}
\author{Junho Yeo}
\address{Independent Researcher}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{December 31, 2026}
\hypersetup{pdfauthor={Junho Yeo},pdftitle={Limits of matchings circuits: factor-critical quotients and the sharp cost of unit ports}}
\begin{document}
\raggedbottom
\begin{abstract}
How many vertices are needed to realize a limiting boundary law of matchings circuits? We characterize all such limits on a fixed graph with fixed port locations. They are exactly the laws realized on quotients obtained by contracting disjoint induced factor-critical subgraphs, with each port following its vertex. Every such law can be approached by assigning a single common weight $t$ to selected edges, with total variation error $O(t^{-1})$.

If the graph and port locations may vary, every limit of circuits on at most $N$ vertices admits an exact realization on at most $N$ vertices with individually weighted ports. With unit ports the sharp worst-case order is $2N-1$ for $N\ge2$. We also determine the exact cost of approximation in terms of the distinct port weights at each quotient vertex. For the match-circuit class of Bulatov et al., failure of closure under limits would force the minimum implementation orders to tend to infinity. We exhibit a five-terminal signature of minimum order eight that is a limit at order six.
\end{abstract}
\maketitle

\section{What changes in the limit?}
A matchings circuit gives a probability distribution on subsets of its labeled external edges, or \emph{ports}. In a limit, ports at distinct vertices can behave as if they shared a vertex.

Put one port at each vertex of a triangle, give the ports weight one, and give the three opposite edges weights $t,2t,3t$. Require every vertex to be covered by an internal edge or a port. The three singleton boundaries have weights $t,2t,3t$; the triple has weight one. As $t\to\infty$ the normalized law tends to
\[
 p(\{1\})=1/6,\qquad p(\{2\})=2/6,\qquad p(\{3\})=3/6.
\]
No finite weights on this triangle with these port locations realize $p$. All three ports would have positive weight, so the triple would have positive weight as well. Yet on a single vertex the law is immediate: give the ports weights $1,2,3$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.83, every node/.style={font=\small},dot/.style={circle,fill=black,inner sep=2pt}]
\coordinate (a) at (0,1.32);\coordinate (b) at (-1.05,-.47);\coordinate (c) at (1.05,-.47);
\draw[thick] (a)--node[left=2pt]{$3t$}(b)--node[below=2pt]{$t$}(c)--node[right=2pt]{$2t$}(a);
\draw (a)--++(0,.52)node[above]{$1$};\draw (b)--++(-.46,-.34)node[left]{$2$};\draw(c)--++(.46,-.34)node[right]{$3$};
\foreach \v in {a,b,c}\node[dot] at (\v) {};
\draw[->,thick] (1.63,.48)--node[above]{$t\to\infty$}(3.35,.48);
\coordinate (d) at (4.53,.48);
\draw (d)--++(0,1.36)node[above]{$1$};\draw(d)--++(-.92,-1.29)node[left]{$2$};\draw(d)--++(.92,-1.29)node[right]{$3$};\node[dot] at (d) {};
\draw[->,thick] (5.77,.48)--node[above]{exact}(7.44,.48);
\draw[thick] (7.92,-.47)--node[left]{$1$}(8.42,.59)--node[above left]{$2$}(9.55,1.32)--node[above right]{$3$}(10.68,.59)--node[right]{$1$}(11.18,-.47);
\draw (7.92,-.47)--++(-.16,-.5)node[left]{$2$};\draw (9.55,1.32)--++(0,.52)node[above]{$1$};\draw (11.18,-.47)--++(.16,-.5)node[right]{$3$};
\foreach \v in {(7.92,-.47),(8.42,.59),(9.55,1.32),(10.68,.59),(11.18,-.47)}\node[dot] at \v {};
\node at (0,-1.58){3 vertices, unit ports};\node at (4.53,-1.58){1 vertex, weights $1,2,3$};\node at (9.55,-1.58){5 vertices, unit ports};
\end{tikzpicture}
\caption{Free ends carry labels and internal edges carry weights. The last two circuits realize the same limit. All fugacities are zero.}\label{fig:triangle}
\end{figure}

The triangle illustrates both questions of this paper. Which vertices can merge in a limit? How much does it cost to separate the ports again if their weights must all be one?

On the path in Figure~\ref{fig:triangle}, removing the vertex of port $1$, $2$ or $3$ leaves a unique perfect matching of weight $1$, $2$ or $3$, respectively. No other boundary is feasible. The \emph{five} vertices are necessary with unit ports, even if the graph and the placement are free (Theorem~\ref{th:sharp}). Theorems~\ref{th:host} and~\ref{th:headline} give the general answers.

\subsection{Model}
Let $G=(V,F)$ be a finite loopless graph and $\pi:E\to V$ a map from a finite set of labels. Port $i$ is a dangling edge incident with $\pi(i)$. Several ports may share a vertex. Write $w_e$ for internal edge weights, $p_i$ for port weights and $z_v$ for vertex fugacities. All are finite nonnegative reals; zero is allowed. A matching uses each vertex at most once. Its weight is the product of the weights of the selected internal edges and ports, times the product of the fugacities at uncovered vertices (monomers). Parallel edges may be combined by adding their weights, so all hosts are taken to be simple.

The signature $f(S)$ sums the weights of matchings using precisely the ports in $S\subseteq E$. For $Z=\sum_S f(S)>0$ the boundary law is $f/Z$. We write $\LL(G,\pi)$ for all these laws and $\UU(G,\pi)$ for the subclass obtained by setting every $p_i=1$. Closures are taken on the full probability simplex on $2^E$, equivalently in total variation. There is no conditioning on boundary size. The order is $|V|$; ports have no external vertices.

\subsection{Results}
A nonempty graph is \emph{factor-critical} if deleting any one vertex leaves a perfect matching. A singleton qualifies. Call a partition $\PP$ of $V$ admissible if every $G[B]$, $B\in\PP$, is factor-critical. The quotient $G/\PP$ has one vertex per part, adjacent parts being those joined by at least one edge in $G$. Write $\pi_{\PP}$ for the composition of $\pi$ with the quotient map.

\begin{theorem}[Fixed graph closure]\label{th:host}
For every finite $G$ and $\pi$,
\begin{equation}\label{eq:host}
 \cl{\LL(G,\pi)}=\bigcup_{\PP\ \mathrm{admissible}}\LL(G/\PP,\pi_{\PP}).
\end{equation}
Each law on the right is the limit of laws on the original host with fixed port weights and fugacities. One can choose every internal edge weight to be constant or equal to $t$ and obtain total variation error $O(t^{-1})$ as $t\to\infty$.
\end{theorem}

Here ``fixed'' in the second assertion means independent of $t$, not given in advance. The partition into singletons is allowed. The reverse inclusion is important: each permitted quotient really occurs in the closure. For the triangle of Figure~\ref{fig:triangle}, the unequal weights can equivalently be placed on the ports before taking the limit with equal internal edge weights.

\begin{corollary}[Fully ported graphs]\label{cor:bip}
If every vertex has a port, then $\LL(G,\pi)$ is closed if and only if $G$ is bipartite.
\end{corollary}

For fixed $E$, let $\BB_N(E)$ and $\UU_N(E)$ be the unions of $\LL(G,\pi)$ and $\UU(G,\pi)$ respectively over graphs of order at most $N$ and all port maps. Write $b(\mu)$ for the least $N$ with $\mu\in\cl{\UU_N(E)}$, and $e(\mu)$ for the least $N$ with $\mu\in\UU_N(E)$, using infinity for an empty minimum. The first quantity is the \emph{unit-port border order}, the second the \emph{unit-port exact order}.

\begin{theorem}[Vertex budgets]\label{th:headline}
For each $N\ge0$, $\BB_N(E)$ is compact. With unit ports, for every $N\ge2$,
\[
 \max_{E,\,\mu:\ b(\mu)\le N} e(\mu)=2N-1.
\]
If every label must occur with positive probability, this maximum is $2N-1$ for odd $N$ and $2N-2$ for even $N$.
\end{theorem}

The maximum ranges over all finite label sets and is attained with just $N$ labels. At $N=1$ the law concentrated on the empty boundary has $(b,e)=(1,2)$ for nonempty $E$. For the triangle in Figure~\ref{fig:triangle}, $(b,e)=(3,5)$, whereas one weighted vertex suffices. The loss can therefore occur even when every label remains active.

\subsection{Proof strategy and consequences}
The first difficulty is that the boundary law forgets which internal matching produced a given boundary. In Section~\ref{sec:closure} we pass to the distribution of full configurations. Its limiting support lies on a face of a matching polytope. Deleting unused edges need not isolate that face: an odd set may be tight. We contract a factor-critical set and sum the weights of its internal completions for each possible attachment. This preserves the relative weights of \emph{all} boundaries, not just the list of feasible ones. Conversely, near-perfect matchings inside each part supply the leading coefficient of a single-parameter lift.

The structure theorem has three consequences.
\begin{itemize}
\item \emph{Recovery.} When every vertex has a port and every label occurs, the law determines the partition and the quotient weights up to vertex scaling. Minimizing the number of edges assigned the common weight $t$ is NP-hard even for the uniform law on singletons (Section~\ref{sec:recover}).
\item \emph{Unit ports.} Each part of the partition must have odd size and must accommodate the distinct weights at its ports. These two requirements alone determine the border order. An expansion and a matching lower bound determine the largest exact order at each border order and maximum boundary size (Section~\ref{sec:cost}).
\item \emph{Perfect matchings.} With zero fugacities the same contractions apply to perfect coverage. Section~\ref{sec:fourier} relates closure in all arities to a question about functional clones and exhibits a five-terminal jump in order even for strictly positive inverse Walsh transforms.
\end{itemize}

\subsection{Relation to prior work}
McQuillan's matchings circuits have unit external edges and nonnegative rational internal parameters \cite[Section~7]{mcq}. We allow real parameters as in \cite{yeo2,yeo3}. Over the rationals, even a single vertex with a unit port can approach an irrational probability by varying its fugacity.

Bulatov, Goldberg, Jerrum, Richerby and \v{Z}ivn\'y asked whether the match-circuit class $\mathcal M$ is an $\omega$-clone \cite[Section~8.1]{bgjrz}. Theorem~51 of that paper establishes closure under finite operations. The issue is the additional operation of taking limits, which Backens and Goldberg explicitly omit in their related treatment of Holant clones \cite[p.~10, footnote~2]{bg}. We show that a counterexample would require the minimum implementation orders to tend to infinity (Section~\ref{sec:fourier}).

The proof of \cite[Theorem~64]{bgjrz} constructs ternary implementations. At arity four, Cai and Liu \cite[Definition~13, Theorem~15 and Remark~20]{cl} characterize nonnegative perfect-matching signatures by parity and complementary-product inequalities, extending \cite[Lemma~56]{bgjrz}. These closed conditions imply ordinary closedness at arity four without prescribing the size of the graph. Our question fixes the graph or the vertex budget and allows arbitrary arity.

\emph{Faces and contractions.} For plane bipartite networks, Postnikov \cite[Section~18]{post} and Postnikov, Speyer and Williams \cite[Theorem~7.3 and Corollary~7.4]{psw} give closely related boundary descriptions by removal of edges. In the bipartite model the matching polytope has no need for additional odd-set constraints. In general graphs a limit can require identification of vertices even if all labels remain active. Ercan \cite[Lemma~4.2]{ercan} already uses an exposed support of the full configuration distribution to constrain limiting boundary supports. The log-linear description of relative weights on a face is classical \cite{gms,rka}. The question here is how to realize all those relative weights by another graph.

Odd-set contraction is central to Edmonds' matching theory \cite{ed}. For permanent shrinking on ordinary matching faces see \cite[Section~5.3]{pul}; for perfect-matching faces see \cite{av,st}. Li \cite[Lemma~7.2]{li} contracts an odd set for terminal feasibility. Numerical aggregation also has precedent. \v{S}tefankovi\v{c}, Vigoda and Wilmes \cite[Algorithm~1]{svw} use deletion counts to weight contracted edges. In their treatment of counting maximum matchings, Arvind, Chakraborty, Datta and Khan \cite[Application~2.2 and Theorem~5.5]{acdk} sum near-perfect matching counts over attachment vertices of Gallai--Edmonds components, including unused components. For aggregation of perfect-matching generating functions across bipartite tight cuts see \cite[proof of Lemma~6.7]{gtw}. Our argument uses weighted sums for every boundary simultaneously and realizes the reverse direction for each admissible quotient. The unit-port bounds then follow by keeping track of which labels were originally indistinguishable.

\section{From a limiting face to a quotient}\label{sec:closure}
The internal matching determines which vertices are free to use ports. We first isolate the internal matchings that survive in the limit, keeping the conditional choices at their free vertices. We then contract an odd set on which all surviving matchings use as many internal edges as possible. The key point is that one set of quotient weights accounts for every boundary simultaneously.

\subsection{Cumulative weights}
Write $\mathcal M(G)$ for the set of matchings of $G$, viewed as partitions of $V$ into pairs in $F$ and singletons at the exposed vertices. A \emph{block profile} assigns to each pair $uv\in F$ the constant function $F_{uv}(S)=w_{uv}$ and to each singleton $v$ the function
\[
 F_v(S)=z_v+\sum_{i\in S:\,\pi(i)=v}p_i.
\]
Subscripts distinguish these functions from the edge set $F$. Given the internal matching, each exposed vertex can independently remain uncovered or use one of its ports in $S$. Thus
\begin{equation}\label{eq:cdf}
 g(S):=\sum_{T\subseteq S}f(T)=\sum_{M\in\mathcal M(G)}\prod_{B\in M} F_B(S).
\end{equation}
The ratio $g(S)/g(E)$ is the probability that the entire boundary lies in $S$. By inclusion--exclusion, these ratios determine the joint law. Restricting the sum over $M$ to a common family for all $S$ and renormalizing therefore amounts to conditioning on the internal matching belonging to that family.

\begin{lemma}[The surviving configurations]\label{lem:survive}
Given a convergent sequence of boundary laws on a fixed host with a fixed port map, choose realizations and pass to a subsequence. There is a nonempty exposed face of the matching polytope whose matchings $\mathcal A$ have total probability tending to one. Restricting \eqref{eq:cdf} to $\mathcal A$ and renormalizing preserves the limit. If $\mathcal A$ consists of all matchings using only blocks from some allowed list, the limit is realizable on the original host with the original port map.
\end{lemma}
\begin{proof}
Write $F_B^{(n)}=d_B^{(n)}K_B^{(n)}$, where $d_B^{(n)}=F_B^{(n)}(E)$, taking $K_B^{(n)}\equiv1$ when $d_B^{(n)}=0$. For a pair, $K_B^{(n)}$ is identically one. For a singleton, its coefficients form a probability vector on the local choices of a monomer or a port. The law of the internal matching is
\[
 \nu_n(M)=\frac{1}{g_n(E)}\prod_{B\in M}d_B^{(n)}.
\]
By compactness, pass to a subsequence on which these laws and all local probability vectors converge, with limits $\nu$ and $K$, respectively. For every $S$ we have
\[
 \lim_n\frac{g_n(S)}{g_n(E)}=\sum_M\nu(M)\prod_{B\in M}K_B(S).
\]

Set $\mathcal A=\operatorname{supp}\nu$. We recall the finite log-linear argument \cite{gms,rka,ercan} showing that for some $r,d_B>0$ and $c_B\in\mathbb R$,
\begin{equation}\label{eq:toric}
 \mathcal A=\operatorname*{arg\,max}_{M\in\mathcal M(G)}\sum_{B\in M}c_B,
 \qquad \nu(M)=\one_{M\in\mathcal A}\,r\prod_{B\in M}d_B.
\end{equation}
For this argument alone, perturb any zero factors to positive values and renormalize, changing $\nu_n$ by at most $1/n$ in total variation. The logarithms of the resulting laws lie in the linear space of functions $M\mapsto b+\sum_{B\in M}\theta_B$. Their restrictions to $\mathcal A$ converge to $\log(\nu|_{\mathcal A})$. The restriction map has closed image and a linear right inverse on its image. Applying this inverse gives convergent lifts, whose limit yields the positive factors in \eqref{eq:toric} by exponentiation. Subtract the lifts from the logarithms. The differences vanish on $\mathcal A$ and tend to $-\infty$ elsewhere, so one sufficiently late difference exposes precisely the matchings in $\mathcal A$. The score is affine in edge coordinates, since each singleton indicator equals one minus the sum of the incident edge indicators.

Conditioning on $\mathcal A$ changes the boundary law by at most $\nu_n(\mathcal A^c)\to0$ in total variation, since the original law is a mixture of the conditional laws on the event and its complement whenever both have positive mass. In the allowed-list case, set $d_B=0$ for blocks absent from every member of $\mathcal A$. The profile $d_B K_B$ now gives exactly the internal law $\nu$ after normalization, and hence the desired boundary law.
\end{proof}

\subsection{Choosing a contractible set}
A forbidden edge or a vertex that must be covered by an internal edge can be handled simply by deleting a block. The next lemma locates an odd set to contract when such deletions do not suffice.

For odd $T\subseteq V$ of size at least three write $k_T=(|T|-1)/2$. The odd-set inequality on $T$ is $x(F[T])\le k_T$, where $F[T]$ consists of edges inside $T$ and $x(H)=\sum_{e\in H}x_e$.

\begin{lemma}[A factor-critical tight set]\label{lem:face}
For $\mathcal A$ as in Lemma~\ref{lem:survive}, either every matching using only its blocks is in $\mathcal A$, or there is an odd set $T$ of size at least three such that $G[T]$ is factor-critical and every member of $\mathcal A$ uses exactly $k_T$ edges of $F[T]$.
\end{lemma}
\begin{proof}
By Edmonds' theorem \cite{ed}, nonnegativity, vertex degree bounds and the odd-set inequalities describe the matching polytope. It suffices to keep the odd-set bounds on induced factor-critical graphs. This also follows from the classical facet description \cite{pul,ben}; here is a short argument. If a vector satisfying the reduced system violates some odd bound, take an inclusion-minimal violated $T$. Scale the restriction to $F[T]$ by $k_T/x(F[T])<1$. It satisfies every odd bound in $G[T]$, with equality for $T$, and each vertex degree is strictly less than one. It is a mixture of matchings of $G[T]$, necessarily all of size $k_T$ on the support. Each vertex is missed with positive probability, so $G[T]$ is factor-critical, a contradiction.

If no retained odd bound is tight on all of $\mathcal A$, the barycenter $b$ of its incidence vectors has slack at every such bound. Let $M$ use only blocks that occur in $\mathcal A$. Then $b+\epsilon(b-\one_M)$ remains feasible for sufficiently small $\epsilon>0$: every edge coordinate or degree slack zero at $b$ is also zero at $M$. This uses the fact that singleton blocks encode degree slacks. If $M$ had smaller score in \eqref{eq:toric}, this extrapolated point would exceed the maximum. Hence $M\in\mathcal A$.
\end{proof}

\subsection{Summing all lifts}
At a finite stage, we retain \emph{all} matchings tight on $T$, not just those in $\mathcal A$. This leaves the internal completions in $T$ unrestricted once their unique exposed vertex is specified. For $u\in T$ let $Z_u$ be the weighted sum of all perfect matchings on $G[T]-u$ with the current edge weights, possibly zero. Replace $T$ by a vertex $t$, adjacent to exactly those exterior vertices with a neighbor in $T$, and move every port of $T$ to $t$. Leave exterior blocks unchanged and set
\begin{equation}\label{eq:contract}
 F'_t(S)=\sum_{u\in T} Z_u F_u(S),\qquad
 w'_{tv}=\sum_{u\in T} Z_u w_{uv}\quad(v\notin T),
\end{equation}
taking missing edges as zero. The first formula puts fugacity $\sum_u Z_u z_u$ at $t$ and gives each port originally at $u$ the weight $Z_u p_i$. It preserves the entire singleton choice, including the option of using no port.

Each retained matching has a unique vertex $u\in T$ outside the internal pairs. This vertex either forms a singleton or is matched to $v\notin T$. Conversely, the two sums in \eqref{eq:contract} enumerate all lifts of the unique block through $t$. All other blocks are unchanged. Thus the quotient cumulative weights satisfy
\[
 g'(S)=\sum_{M:\,|M\cap F[T]|=k_T}\prod_{B\in M}F_B(S)\qquad(S\subseteq E).
\]
By inclusion--exclusion this identity holds for the exact boundary weights as well, before any normalization.

\begin{proof}[Proof of Theorem~\ref{th:host}, forward inclusion]
We induct on the order of the host. If the surviving face is specified by allowed blocks alone, Lemma~\ref{lem:survive} realizes the limit. This includes the base cases of order at most two. Otherwise Lemma~\ref{lem:face} supplies $T$. Keep every matching tight on $T$ in each original approximant. This event contains $\mathcal A$, so its probability tends to one. Conditioning is therefore defined for all sufficiently late terms and preserves the limiting law. By \eqref{eq:contract} the conditioned laws are realized on a common smaller host with a fixed port map, to which the induction hypothesis applies.

Contractions compose. If a collection of factor-critical parts induces a factor-critical graph in the quotient, delete an arbitrary vertex in their union. Match the rest of its own part internally, and perfectly match the other parts in the quotient. For each matched pair of parts choose one witnessing crossing edge, then match the rest of each part internally. This proves factor-criticality of the union. The resulting host is the quotient by the final partition.
\end{proof}

\subsection{A single scale realizes all quotients}
\begin{proof}[Proof of Theorem~\ref{th:host}, reverse inclusion]
Fix an admissible partition $\PP$ and a quotient realization with signature $f$. For $u\in B\in\PP$ put $n_u=\#\mathrm{PM}(G[B]-u)>0$, counting the empty matching once. Give all within-part edges weight $t$. For each quotient edge $BC$ choose one original edge $uv$ across those parts and assign it weight $w_{BC}/(n_u n_v)$. Set other crossing weights to zero. Give each original port $i$ weight $p_i/n_{\pi(i)}$, and put fugacity $z_B/(|B|n_u)$ at $u\in B$.

Set $K=\sum_{B\in\PP}(|B|-1)/2$. No matching uses more than $K$ edges within parts. Equality means that each part leaves exactly one vertex for a crossing edge or a singleton. After removing the factor $t^K$, each such vertex $u$ contributes $n_u$ internal completions. These cancel the denominators at a port or at the two ends of a chosen crossing edge. For a monomer the sum over $u\in B$ gives $\sum_{u\in B} n_u z_B/(|B|n_u)=z_B$. Thus for each boundary the coefficient of $t^K$ is precisely its quotient weight, and the new signature is
\[
 f_t=t^K f+\sum_{j<K}t^j h_j,\qquad h_j\ge0.
\]
If $Z=\|f\|_1>0$, the normalized distribution is a mixture containing the target with weight $t^K Z/\|f_t\|_1$. For $t\ge1$,
\[
 \TV(f_t/\|f_t\|_1,f/Z)\le 1-\frac{t^K Z}{\|f_t\|_1}\le\frac{\|f_1\|_1-Z}{t Z}.
\]
Indeed the lower powers contribute at most $t^{K-1}(\|f_1\|_1-Z)$ in total, and contribute nothing if $K=0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bip}]
A factor-critical graph of order at least three has an edge. If the graph were bipartite, deleting either endpoint of this edge would have to leave equally many vertices on the two sides, which is impossible. Thus on a bipartite host only the singleton partition occurs in \eqref{eq:host}, giving closedness. Conversely, in a nonbipartite graph contract the vertices of any odd cycle. Its induced graph is factor-critical. On the quotient put positive weights on every port, zero fugacities and zero internal weights. Every quotient vertex has a port, so the positive boundaries are precisely the choices of one port per part. Every port occurs, but every such boundary has fewer than $|V|$ labels. In an original realization every port would then have positive weight, so choosing one port at each vertex would give a positive boundary of size $|V|$, a contradiction.
\end{proof}

\begin{corollary}[Weighted budgets]\label{cor:budget}
The set $\BB_N(E)$ is compact. If $\BB_N(E)$ is nonempty, every target law has a nearest law in $\BB_N(E)$ in total variation. If no finite circuit realizes a limiting law, the orders of any approximating sequence tend to infinity.
\end{corollary}
\begin{proof}
There are finitely many hosts and port maps up to relabeling for a fixed budget. Each quotient in \eqref{eq:host} has at most the original order. Thus by \eqref{eq:host} the closure of each class in the finite union is contained in $\BB_N(E)$. The union is therefore closed in the compact probability simplex. The other claims follow from compactness and continuity, since a bounded subsequence would give an exact realization.
\end{proof}

\section{Reading a quotient from a law}\label{sec:recover}
Suppose each vertex of $G$ has a port and every label is active, meaning that its probability of occurrence is positive. Under these hypotheses the support of the law determines which vertices have merged. Probabilities of transversals and of boundaries omitting one or two parts then determine the weights up to scaling.

\begin{proposition}[Recovery from co-occurrence]\label{prop:recover}
Suppose $\pi$ is surjective and $\mu\in\cl{\LL(G,\pi)}$ has all labels active. In any realization on an admissible quotient of this host, the vertices of two distinct labels lie in the same part if and only if no positive boundary contains both labels. Consequently, the partition of the original vertices is unique. If it has $k$ parts then $k$ is the least order of an exact realization, even allowing other hosts and incidences. The weights on the simple quotient are determined up to vertex scaling.
\end{proposition}
\begin{proof}
At a common vertex two ports cannot coexist. At different vertices, choose both and complete a transversal by taking one port at each other vertex. Activity forces every chosen weight to be positive. Thus non-co-occurrence, with the diagonal included, partitions the labels into the fibers of $\pi_{\PP}$. Since $\pi$ is surjective, their images under $\pi$ recover the parts of $\PP$. A positive transversal has size $k$, so no smaller graph can realize the law.

For each part $B$ take a representative label $i_B$ and let $H$ be the transversal of these labels. Multiplying every port weight and fugacity at a vertex by $c>0$ and every incident edge weight by $c$ multiplies every configuration by $c$. Use this gauge to set each representative weight to one. For any label $j$ with $\pi(j)\in B$ we obtain
\begin{align*}
 p_j &=\frac{\mu((H\setminus\{i_B\})\cup\{j\})}{\mu(H)},\qquad
 z_B=\frac{\mu(H\setminus\{i_B\})}{\mu(H)},\\
 w_{BC}&=\frac{\mu(H\setminus\{i_B,i_C\})}{\mu(H)}-z_Bz_C\qquad(B\ne C).
\end{align*}
Indeed, the full transversal has raw weight one. Replacing a representative records the new port weight; omitting it forces a monomer. Omitting two leaves a choice between two monomers and their joining edge, with $w_{BC}=0$ for a nonedge. This determines every parameter in the chosen normalization.
\end{proof}

Thus one may test an input law by checking the indicated equivalence relation, containment of each original port fiber in one class, factor-criticality of the parts, positivity of $\mu(H)$, and nonnegative recovered parameters with no forbidden edges. Finally compare the resulting normalized signature on all boundaries. This last check is essential. If it succeeds the reverse inclusion of Theorem~\ref{th:host} applies. The claim is about identification, not polynomial-time computation in the number of labels.

\subsection{How many edges must carry the large parameter?}
Fix the same fully ported host and active law $\mu\in\cl{\LL(G,\pi)}$. Consider only lifts of the following form: the weights of the edges in $D\subseteq F$ are exactly $t$, and all other parameters, including port weights and fugacities, are independent of $t$. Let $s_G(\mu)$ be the least $|D|$ giving limit $\mu$. The restriction to this particular form matters: without it vertex scaling can make every parameter bounded. For a factor-critical graph $H$ write $\kappa(H)$ for the minimum size of a factor-critical spanning subgraph, counting edges. For related edge-minimal spanning subgraphs see \cite[proof of Lemma~2]{mo}. The next result identifies this graph parameter with a cost of approximating a prescribed law.

\begin{theorem}[Cost of a single scale]\label{th:sparse}
Let $\PP$ be the partition recovered in Proposition~\ref{prop:recover}. Then
\[
 s_G(\mu)=\sum_{B\in\PP}\kappa(G[B]).
\]
\end{theorem}
\begin{proof}
The reverse construction in Theorem~\ref{th:host} works on any factor-critical spanning subgraph of each part: use its deletion counts and put weight zero on the unused within-part edges. This proves the upper bound.

For the other direction, put $H=(V,D)$. Activity forces every fixed port weight to be positive. Each matching of $H$ can be completed by ports at all exposed vertices. Thus the highest power of $t$ in the total mass is the matching number of $H$. Only configurations whose $D$-edges form a maximum matching contribute to the limit. Their fixed factors give the coefficients of this highest power in the boundary weights. Since a label at each vertex occurs in the limit, each vertex is missed by some maximum matching of $H$.

We recall the matching argument showing that each component of such an $H$ is factor-critical. Average the incidence vectors of all maximum matchings, obtaining $x$ with every degree strictly below one. Each edge lies inside a tight odd set. Otherwise its coordinate could be increased slightly without violating Edmonds' inequalities, contradicting maximality of $x(D)$. Include singletons among the tight odd sets. Two distinct inclusion-maximal ones $A,B$ cannot meet. Put $I=A\cap B$. If $I$ is odd, then so is $A\cup B$, and
\[
 x(D[A])+x(D[B])\le x(D[I])+x(D[A\cup B]).
\]
The odd-set bounds on the right sum to the left side. Thus $A\cup B$ is tight, contradicting maximality. If $I$ is nonempty and even, the differences $A\setminus B$ and $B\setminus A$ are odd, so
\begin{align*}
 x(D[A])+x(D[B]) &\le x(D[A\setminus B])+x(D[B\setminus A])
                        +\sum_{v\in I}\deg_x(v)\\
 &< (|A|-1)/2+(|B|-1)/2,
\end{align*}
again impossible. In every maximum matching the restriction to each maximal tight set misses exactly one vertex, since the average attains the odd-set bound. Any vertex can be the one missed, so each such set induces a factor-critical graph in $H$. A factor-critical graph is connected: otherwise deleting a vertex outside any given component shows that component has even order, contradicting odd total order. As every edge is internal to a maximal tight set, these sets are the components of $H$.

Each maximum matching therefore misses precisely one vertex of each component. Any choice of the missed vertices is possible simultaneously. Using ports at all of them shows that labels in distinct components co-occur in the limit, whereas labels in one component cannot. The recovered parts are therefore precisely these components, and $D$ contains at least $\kappa(G[B])$ edges in each part $B$.
\end{proof}

\begin{corollary}[The uniform singleton law]\label{cor:hard}
Give each vertex of a simple graph $G$ of odd order $n\ge3$ exactly one port. Let $\mu$ be uniform on singleton boundaries. Deciding whether this law is a limit with at most $n$ edges of weight $t$ and all other parameters fixed is NP-complete, even on factor-critical hosts. The decision remains NP-complete with unit ports.
\end{corollary}
\begin{proof}
If such a lift exists, the singleton law has one recovered part, since no two labels co-occur. The lower-bound argument of Theorem~\ref{th:sparse} shows that the edges carrying $t$ form a factor-critical spanning graph. Such a graph on at least three vertices has minimum degree two: deleting the neighbor of a leaf would isolate it. With at most $n$ edges, every degree is therefore two. Connectedness makes this graph a Hamiltonian cycle. Conversely an odd Hamiltonian cycle with edge weights $t$, unit ports, zero fugacities and all other edge weights zero works, since each vertex deletion leaves a path with a unique perfect matching. Thus in either port convention a Hamiltonian cycle is a necessary and sufficient certificate, verifiable in polynomial time.

For hardness we reduce from undirected Hamiltonian path on nonempty graphs \cite{gj}. Given a graph on $m\ge1$ vertices, replace each vertex by a disjoint four-vertex path. For each input edge join the two pairs of path endpoints by all four possible edges. Add a vertex $r$ adjacent to all path endpoints. This polynomial construction gives a simple graph of odd order $4m+1$. It is factor-critical: after deleting $r$, match each path internally. After deleting a path vertex, exactly one remaining segment of that path has odd order. Match its original endpoint to $r$ and pair the remaining even segments and intact paths internally. A Hamiltonian cycle traverses each path consecutively because its two interior vertices have degree two. Removing $r$ and contracting each path yields a Hamiltonian path in the input. Conversely, traverse the replacement paths in the order of an input Hamiltonian path. The four edges at each transition permit either orientation, and the two free endpoints close the cycle through $r$. This also works for $m=1$.
\end{proof}

The hardness concerns the number of edges carrying $t$. On every factor-critical host the singleton law already belongs to the weighted closure: contract the entire graph and give the ports equal positive weights and the single vertex fugacity zero.

\section{Unit ports and the cost of odd parts}\label{sec:cost}
Vertex scaling can set a single positive port weight to one. It cannot
change the ratio of two weights at the same vertex. In a limit, the
resulting constraint depends on which ports shared a vertex \emph{before}
contraction.

\begin{theorem}[Unit closure on a fixed host]\label{th:units}
For every finite $G$ and port map $\pi$, the closure $\cl{\UU(G,\pi)}$
consists of the laws admitting a weighted realization on an admissible
quotient in \eqref{eq:host} such that, for all $i,j\in E$,
\begin{equation}\label{eq:fibers}
 \pi(i)=\pi(j)\quad\Longrightarrow\quad p_i=p_j.
\end{equation}
In particular, the weighted and unit closures coincide for injective $\pi$.
\end{theorem}
\begin{proof}
Replace each nonempty fiber $\pi^{-1}(v)$ of size $s_v$ by a single
virtual port at $v$. To split a virtual boundary, independently replace
each selected port by a uniformly chosen label from its fiber. This
defines a continuous linear map on probability vectors. Splitting a port
of weight $p$ amounts to giving its $s_v$ labels weight $p/s_v$ each:
at most one can occur, and their total weight is $p$.

Thus the original unit laws are the images of the virtual laws with
weights $s_v$. These virtual laws have the same closure as those with
arbitrary weights. Indeed, any positive virtual weights can be scaled
to $s_v$ by the vertex scaling in the proof of Proposition~\ref{prop:recover},
and zero weights can be approximated by positive ones since $Z>0$.
As the virtual closure is compact, its image is the closure of the
images. Apply Theorem~\ref{th:host} to the virtual ports and split them
on each quotient. This gives exactly \eqref{eq:fibers}: conversely,
within each original fiber one simply sums the equal weights. Distinct
fibers need not have equal weights even when their vertices merge.
\end{proof}

When the host is free to vary, we need only count how many original
vertices a quotient vertex requires. Write $\odd(r)$ for the least
positive odd integer at least $r$, so $\odd(0)=1$. For a weighted
realization $Q$ with port map $\pi_Q$, put
\[
 r_v=\#\{p_i:i\in E,\ \pi_Q(i)=v\},\qquad
 c(Q)=\sum_{v\in V(Q)}\odd(r_v).
\]
Thus $r_v$ counts distinct weights at $v$, including zero if present.
A vertex without ports costs one.

\begin{corollary}[Border order formula]\label{cor:border}
For every law $\mu$ on a finite label set, $b(\mu)=\min_Q c(Q)$,
where $Q$ ranges over all weighted realizations of $\mu$ and the empty
minimum is infinite.
\end{corollary}
\begin{proof}
We may complete any host by adding edges of weight zero. In a complete
graph the factor-critical induced subgraphs are exactly those of odd
order. At any finite approximation budget there are only finitely many
orders and port maps up to relabeling, so we can pass to a subsequence
with both fixed. By Theorem~\ref{th:units} the limit has a weighted
quotient realization $Q$. Each part giving rise to $v$ needs at least
one original vertex for each distinct weight at $v$ and has positive
odd size, hence size at least $\odd(r_v)$.

Conversely, given $Q$, partition a complete graph of order $c(Q)$ into
parts of sizes $\odd(r_v)$. Within each part put each weight class on a
separate vertex. This placement satisfies \eqref{eq:fibers}, and the
quotient supports $Q$ by assigning weight zero to missing edges. Theorem~\ref{th:units}
now gives approximation at order $c(Q)$.
\end{proof}

\subsection{Sharp bounds at each maximum boundary size}
For a law $\mu$ of finite border order write $b=b(\mu)$, $e=e(\mu)$ and
\[
 h=\max\{|S|:\mu(S)>0\},\qquad
 \delta=\begin{cases}0& b\equiv h\pmod 2,\\1& b\not\equiv h\pmod 2.\end{cases}
\]
A label is active if it occurs with positive probability. For $h>0$ we
call the law \emph{active} if every label is active and \emph{mixed}
otherwise.

\begin{theorem}[Sharp bounds at fixed maximum boundary size]\label{th:sharp}
For each $h\ge2$, the table gives all possible finite border orders $b$
and, for each such $b$, the maximum exact order over all finite label
sets and laws with these values of $h$ and $b$.
\[
\begin{array}{lcc}
\toprule
 &\text{Admissible } b&\max e\\ \midrule
 \text{Active}&b\ge h&2b-h-\delta\\
 \text{Mixed}&b\ge h+1&2b-h+\delta\\ \bottomrule
\end{array}
\]
If $h=1$, let $r$ be the number of distinct positive singleton
probabilities. Regardless of the mass at the empty boundary,
\[
 (b,e)=\begin{cases}
 (\odd(r),2r-1)&\text{for active laws},\\
 (r+1,2r+1)&\text{for mixed laws}.
 \end{cases}
\]
If $h=0$, the pair is $(1,2)$ for $E\ne\varnothing$ and $(0,0)$ for
$E=\varnothing$.
\end{theorem}

The upper bounds come from replacing each weighted vertex by a small
unit circuit. The key is to leave just one vertex available for the
choice formerly made at that vertex.

\begin{lemma}[Expansion]\label{lem:star}
Suppose the ports at a vertex $v$ have $r\ge1$ distinct weights
$p_1,\ldots,p_r$, with $p_1>0$. We can replace $v$ by $2r-1$ vertices
with unit ports, preserving the boundary law. One of the remaining
weights may be zero.
\end{lemma}
\begin{proof}
Use $r$ vertices $c_1,\ldots,c_r$, called columns, with all labels of
weight $p_j$ placed at $c_j$ as unit ports. For each $j\ge2$ add a
portless vertex $a_j$ of fugacity zero and just two incident edges:
\[
 w_{a_jc_j}=1,\qquad w_{a_jc_1}=p_j/p_1.
\]
Set $z_{c_j}=0$ for $j\ge2$ and $z_{c_1}=z_v/p_1$. Reattach the old
edges at $c_1$, dividing their weights by $p_1$ at this endpoint. If
both endpoints are expanded, apply both divisors.

In a positive configuration every $a_j$ must be matched, leaving one
column free. Leaving $c_1$ free has weight one; leaving $c_j$ free for
$j\ge2$ has weight $p_j/p_1$, since only $a_j$ changes partner. In the
latter case the free column must use a port. Thus for each old choice
of port, monomer or incident edge, the total weight is multiplied by
$1/p_1$ at this endpoint. This also gives zero for a port of weight
zero. The common factor cancels on normalization.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{th:sharp} for $h\ge2$]
Take a minimizing $Q$ in Corollary~\ref{cor:border}. We may set every
inactive port weight to zero: no positive configuration uses it.
This cannot increase $r_v$, since a positive weight shared with an
active port at $v$ would make the port active by substitution. Thus
$Q$ remains minimizing. With $k=|V(Q)|$ we have
\[
 b=\sum_v\odd(r_v)\ge k\ge h,\qquad k\equiv b\pmod 2.
\]
Indeed, a positive boundary of size $h$ uses $h$ different vertices.
For a mixed law the zero weight gives a further class, so
$b\ge\sum_v r_v\ge h+1$.

If each vertex bearing ports has a positive port weight, apply
Lemma~\ref{lem:star} at each such vertex and retain the unported vertices.
Each vertex contributes at most $2\odd(r_v)-1$ vertices, whence
\begin{equation}\label{eq:direct}
 e\le 2b-k\le 2b-h-\delta.
\end{equation}
This covers every active law. Otherwise some vertex bears ports but
only of weight zero. It cannot be among the $h$ selected vertices,
so $k\ge h+1$ and parity gives $k\ge h+2-\delta$. Remove all inactive
ports, retain all vertices and expand as before. Restore the inactive
labels as unit ports at one endpoint of a disjoint edge of weight one.
Both new fugacities are zero and the other endpoint has no ports, so
the edge is forced. This gives
\begin{equation}\label{eq:zero}
 e\le 2b-k+2\le 2b-h+\delta.\qedhere
\end{equation}
\end{proof}

For a lower bound, we count how many vertices are needed to prevent
additional ports from being selected. Call two distinct labels $i,j$
\emph{distinguishable} if they co-occur with positive probability or if
\[
 \mu(T\cup\{i\})\ne\mu(T\cup\{j\})
 \quad\text{for some }T\subseteq E\setminus\{i,j\}.
\]

\begin{lemma}[Endpoint count]\label{lem:lower}
An exact unit realization with $M$ vertices bearing ports has order at
least $2M-h$. If some $L$ labels are pairwise distinguishable, then
$M\ge L$ and $b\ge L$.
\end{lemma}
\begin{proof}
Choose a positive configuration selecting $h$ ports. At each of the
$M-h$ other vertices bearing ports, a monomer could be replaced by a
port, and an edge between two such vertices could be replaced by two
ports. Either change would increase the boundary size and preserve
positivity. Thus these vertices must be matched to $M-h$ distinct
vertices without ports.

Two ports of equal weight at one vertex cannot co-occur and have equal
probabilities under substitution in every common context. Hence the
$L$ labels require distinct vertices in any unit realization, and
distinct vertex--weight pairs in any weighted realization. In the
latter case $L\le\sum_v r_v\le c(Q)$, giving the border bound by
Corollary~\ref{cor:border}.
\end{proof}

\subsection{Extremizers}
\begin{proof}[Sharpness in Theorem~\ref{th:sharp} for $h\ge2$]
Fix a proposed border order $b$ in the indicated range. We use two
families. In the first, the endpoint count is tight. In the second,
allowing any one group to be omitted forces one additional vertex.

Divide $K=a+h-1$ active labels into $h$ groups of sizes
$(a,1,\ldots,1)$. Put each group at its own vertex of fugacity zero.
Give the first group port weights $1,\ldots,a$ and the other groups
unit weights. In the mixed case add one label $x$ of weight zero.
A full transversal chooses one active label from each group.
\begin{itemize}
\item \emph{Type I.} Use no internal edges. Place $x$, if present,
at the first vertex. The support consists of all full transversals.
\item \emph{Type II.} Add a vertex of fugacity one, joined by an edge
of weight one to each group vertex. Use no other edges. Place $x$,
if present, at the added vertex. Leaving this vertex uncovered
gives all full transversals. Matching it to a group vertex gives all
transversals omitting just that group. These exhaust the support.
\end{itemize}
All labels are pairwise distinguishable. Active labels across groups
co-occur, those within the first group give different probabilities
with the other groups fixed, and $x$ never occurs. The table records
the choices of $a$, the order $k$ of the weighted realization and the
total label count $L$. Here $1^{h-1}$ denotes $h-1$ entries equal to one.
\[
\begin{array}{cc|ccccc|c}
 &\delta &\text{type}&a&K&k&(r_v)_v &L\\ \hline
 \text{active}&0&\mathrm{I}&b-h+1&b&h&(a,1^{h-1})&b\\
 \text{active}&1&\mathrm{II}&b-h&b-1&h+1&(a,1^{h-1},0)&b-1\\
 \text{mixed}&0&\mathrm{I}&b-h&b-1&h&(a+1,1^{h-1})&b\\
 \text{mixed}&1&\mathrm{II}&b-h&b-1&h+1&(a,1^{h-1},1)&b
\end{array}
\]
In each row $a\ge1$ and every positive $r_v$ is odd. Counting one for
the unported vertex in the second row gives $c(Q)=b$ in all four cases.
For Type I, Lemma~\ref{lem:lower} forces border order at least $L=b$
and exact order at least $2b-h$. Both bounds are therefore attained.

For Type II we claim that
\begin{equation}\label{eq:omission}
 e\ge 2L-h+1.
\end{equation}
Suppose a unit realization had order $2L-h$, the lower bound of
Lemma~\ref{lem:lower}. Then $M=L$, with one label per port vertex and
$L-h$ vertices without ports. Fix a group $j$ and choose a positive
configuration omitting just this group. No two of the $L-h+1$ unused
port vertices can be matched to each other: replacing their edge by
both ports would give size $h+1$. Since only $L-h$ partners without
ports are available, some unused port vertex is a monomer of positive
weight. Substituting its port produces a full transversal, so its label
belongs to group $j$ and cannot be $x$.

Thus every group has a label whose vertex has positive fugacity. The
full transversal of these labels has a positive realization. Replacing
two selected ports by monomers gives a positive boundary of size $h-2$,
contrary to the support. This proves \eqref{eq:omission}.

In the mixed Type II case $L=b$, so the border order is $b$ and
\eqref{eq:omission} gives $e\ge2b-h+1$. In the active Type II case
$L=b-1$, giving $e\ge2b-h-1$. A smaller border order $b'\le b-1$
would imply $e\le2b'-h\le2b-h-2$ by \eqref{eq:direct}, a contradiction.
Thus the prescribed border order and the upper bound on exact order
are attained in both cases.
\end{proof}

\begin{proof}[Theorem~\ref{th:sharp} for $h\le1$]
For $h=1$, one weighted vertex realizes the law with singleton
probabilities as port weights and $\mu(\varnothing)$ as fugacity.
Representatives of the $r$ distinct positive masses, together with
one inactive label if present, are pairwise distinguishable. The lower
bound in Lemma~\ref{lem:lower} therefore matches the expansion in
Lemma~\ref{lem:star}: the exact order is $2r-1$ in the active
case and $2r+1$ in the mixed case.

In the active case $r\le b\le\odd(r)$. For even $r$, a realization of
cost $r$ could have no unported vertices, since its weight classes
already cost at least $r$. Every port weight is positive, so choosing
one port at every vertex gives a positive boundary. The realization
would have exactly one vertex and hence odd cost, a contradiction.
Hence $b=\odd(r)$. In the mixed case $b\ge r+1$. If $r$ is even, the
one-vertex realization including the zero class costs $r+1$. If $r$ is
odd, move all inactive labels to a second, isolated vertex of fugacity
one, keeping their weights zero. The cost is again $r+1$.

For $h=0$ the law is concentrated on the empty boundary. If labels are
present, at least one vertex is needed even for approximation, and one
suffices by letting its fugacity tend to infinity. The forced edge in
the proof of \eqref{eq:zero} gives an exact realization on two vertices,
which are necessary by Lemma~\ref{lem:lower}. If there are no labels,
the empty circuit works.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:headline}]
The weighted assertion is Corollary~\ref{cor:budget}. For $N\ge2$ and
$b\le N$, Theorem~\ref{th:sharp} gives $e\le2N-1$. A mixed singleton
law with $N-1$ distinct positive masses and one inactive label attains
this bound. For odd $N$ one can instead take $N$ distinct positive
singleton masses. For even $N$, active singleton laws have odd
$b\le N-1$, hence $e\le2N-3$, and active laws with $h\ge2$ have
$e\le2N-2$. Type I with two groups of sizes $N-1$ and one attains
the latter bound. The empty label set contributes only $e=0$.
\end{proof}

\subsection{The overhead in terms of the labels}
For an active law declare two labels equivalent if they are equal or
not distinguishable. To check transitivity, suppose $i,j,k$ are distinct
and $i$ is equivalent to $j$, and $j$ to $k$. Both transpositions
preserve the law and together generate the transposition of $i$ and
$k$. Also $i$ and $k$ cannot co-occur, since exchanging $i$ and $j$
would then give a co-occurrence of $j$ and $k$.

\begin{corollary}[Overhead after identifying equivalent labels]\label{cor:additive}
For an active law of finite border order with $m$ equivalence classes,
\[
 0\le e-b\le 2\left\lfloor\frac{m-h}{2}\right\rfloor.
\]
This bound is sharp for every $1\le h\le m$. In particular there is no overhead for $h\ge m-1$.
\end{corollary}
\begin{proof}
In a minimizing weighted realization choose one representative per
class. Move all other labels to their representative's vertex and give
them its weight. A boundary with two members of a class has weight zero
both before and after the change. For every other boundary the new raw
weight equals the old one with representatives substituted, hence the
old weight of the boundary itself by invariance of the law. No $r_v$
increases, so the realization remains minimizing and $\sum_v r_v\le m$.

Let $P$ be the set of vertices bearing ports. Then $|P|\ge h$. Unported
vertices cost one in both constructions. By Lemma~\ref{lem:star},
\begin{align*}
 0\le e-b
 &\le\sum_{v\in P}\bigl(2r_v-1-\odd(r_v)\bigr)
   =2\sum_{v\in P}\left\lfloor\frac{r_v-1}{2}\right\rfloor\\
 &\le 2\left\lfloor\frac{m-h}{2}\right\rfloor.
\end{align*}
Here $b\le e$ follows directly from the definitions.

For equality use the full transversals of Type I with $a=m-h+1$,
also allowing $h=1$. All $m$ labels are distinguishable. The endpoint
count and expansion give $e=2m-h$, and
\[
 m\le b\le\odd(a)+h-1=m+\one_{a\text{ even}}.
\]
At cost $m$ every vertex must bear a port, since the $m$ distinct
vertex--weight pairs already exhaust the budget. Choosing a port at
every vertex then forces the order to be exactly $h$. Labels from
different groups co-occur, so the $h$ groups occupy disjoint nonempty
sets of vertices, necessarily singletons. An even $a$ would therefore
force cost at least $m+1$. Thus $b=m+\one_{a\text{ even}}$, giving the
claimed difference.
\end{proof}

\section{Perfect matchings and Fourier signatures}\label{sec:fourier}
The limit operation in the definition of an $\omega$-clone requires all approximants to belong to the functional clone generated by a single finite subset \cite[Section~1.1]{bgjrz}. We impose no such restriction. Instead, we bound the number of internal vertices and ask what happens to that bound in the limit. Here it is essential to keep track of the overall scale of a signature.

Identify Boolean vectors with subsets of the label set $E$, where $|E|=k$. We use the Walsh transform and its inverse in the convention of \cite[Definition~3]{bgjrz}:
\[
 \widehat f(S)=2^{-k}\sum_{x\subseteq E}(-1)^{|S\cap x|} f(x),
 \qquad f(x)=\sum_{S\subseteq E}(-1)^{|S\cap x|}\widehat f(S).
\]
A nonnegative function $f$ belongs to $\mathcal M$ if $\widehat f$ is the signature of a match-circuit \cite[Definitions~5 and~8]{bgjrz}. Such a circuit has $n\ge k$ internal vertices, each covered exactly once, and $k$ unit terminals. In our notation this means zero fugacities and unit ports, with zero-weight internal edges omitted. We count only internal vertices. The signature must be \emph{raw}: equality after normalization does not suffice.

\begin{proposition}[Bounded perfect implementations]\label{prop:zero}
The weighted closure formula in Theorem~\ref{th:host} holds with all fugacities zero on both sides. Consequently, for $k\ge1$, a nonzero coefficientwise limit of raw $k$-terminal match-circuit signatures of order at most $N$ has an exact unit-terminal implementation of order at most $N+2k$.
\end{proposition}
\begin{proof}
The lift in Theorem~\ref{th:host} preserves zero fugacities. For the forward inclusion, consider a singleton occurring in a surviving matching in Lemma~\ref{lem:survive}. That matching has positive limiting probability, so the singleton has positive weight eventually. Its normalized profile therefore has zero constant term, also in the limit. In the allowed-list case all other singletons receive weight zero. In the contraction case we apply \eqref{eq:contract} to the original profiles at each finite stage, so the new fugacity is again zero. This proves the restricted formula.

Let $q_j\to q\ne0$ be the given signatures. Since they are nonnegative, their total masses converge to $Z=\sum_S q(S)>0$. Normalize the tail of the sequence. The finite-union argument of Corollary~\ref{cor:budget}, now with zero fugacities, realizes $q/Z$ as a law on at most $N$ vertices with weighted ports. Denote the raw signature of this realization by $a q$ for some $a>0$.

Replace each port of weight $p$ at $v$ by a path $v$--$u$--$w$ with new vertices $u,w$, edge weights $p,1$ and a unit terminal at $w$. If the terminal is not selected, $uw$ is forced. If it is selected, $vu$ is forced, or the selection is impossible when $p=0$ and $vu$ is omitted. Thus the paths preserve the raw signature and add $2k$ vertices, ensuring order at least $k$. Since $k\ge1$, there is an original vertex, and it now carries no terminal. Multiply every edge weight incident with this vertex by $1/a$. Each perfect matching uses exactly one such edge, so the new signature is $q$.
\end{proof}

Now let $f_j\in\mathcal M$ converge to $f$ at fixed arity. Then $f\ge0$ and $\widehat f_j\to\widehat f$ by continuity. The zero signature is realized by adding an isolated internal vertex to $k$ distinct vertices bearing the terminals. At arity zero a single edge realizes any positive constant. In all other cases, a subsequence on which $\widehat f_j$ has implementations of bounded order gives $f\in\mathcal M$ by Proposition~\ref{prop:zero}. Thus if $f\notin\mathcal M$, for every $N$ only finitely many $\widehat f_j$ admit implementations of order at most $N$.

\subsection{A five-terminal limit of order eight}
The order bound cannot in general be kept at $N$, even when the inverse transforms are strictly positive. Take six internal vertices $1,2,3,d,e,x$ and put a unit terminal at each vertex except $x$. For $t\ge5$ use precisely the edges
\[
 w_{23}=t,\quad w_{13}=2t,\quad w_{12}=3t,\quad
 w_{xd}=1/t,\quad w_{xe}=2/t,\quad w_{1d}=12.
\]
Write $id$ for $\{i,d\}$ and similarly for other boundaries. The nonzero entries of the raw signature are
\[
\begin{array}{c|rrrrrr}
 S&\varnothing&id&ie&23&123d&123e\\ \midrule
 q_t(S)&24&2i&i&24/t&2/t&1/t
\end{array}\qquad (i=1,2,3).
\]
Indeed, choosing $xd$ forces terminal $e$, while choosing $xe$ leaves either terminal $d$ or edge $1d$. When $d$ or $e$ is selected, the triangle contributes either terminal $i$ and its opposite edge, or all three terminals. In the edge case the remaining vertices $2,3$ use their edge or both terminals.

Let $q=\lim_{t\to\infty}q_t$. The nonempty coefficients of $q_t$ sum to $18+27/t$, so every value of its inverse Walsh transform is at least $24-18-27/t>0$. For $q$ the same estimate gives a lower bound of $6$.

\begin{proposition}[A five-terminal order gap]\label{prop:eight}
The least order of a unit-terminal match-circuit implementing $q$ is eight. The least uniform order bound for approximation is six.
\end{proposition}
\begin{proof}
Unit terminals at the same vertex cannot occur together and are interchangeable. The positive entries $q(id)$ and $q(ie)$ separate each $i$ from both $d$ and $e$. The three distinct values $q(id)$ separate $1,2,3$, and $q(1d)\ne q(1e)$ separates $d,e$. Thus the terminals require five distinct vertices. Since $q(\varnothing)>0$, the order must be even. These strict conditions persist in a neighborhood of $q$, so approximation requires at least six vertices. The family $q_t$ attains this bound.

For exact realization, Lemma~\ref{lem:lower} applied after normalization gives order at least $2\cdot5-2=8$, since the largest positive boundary has size two. Conversely, join two vertices by an edge of weight $24$. Give the first vertex ports $1,2,3$ of weights $1,2,3$ and the second ports $d,e$ of weights $2,1$. A perfect matching uses the edge or one port at each end, giving exactly $q$. Convert just the three nonunit ports by the paths in Proposition~\ref{prop:zero}. This adds six vertices without changing any coefficient.
\end{proof}

By continuity in both directions of the Walsh transform, the same orders apply to the strictly positive inverse transform of $q$ in $\mathcal M$, with strictly positive approximants.

\subsection{Ordinary closure without an order bound}
We next relate closure for boundary laws to closure for $\mathcal M$. Eliminating fugacities introduces one additional label, so we quantify over all arities at once.

\begin{proposition}[Equivalence of ordinary closure questions]\label{prop:walsh}
The following are equivalent:
\begin{enumerate}
\item For every finite $E$, the set $\bigcup_N\BB_N(E)$ is closed.
\item In every arity, $\mathcal M$ is closed in the ordinary Euclidean topology.
\end{enumerate}
\end{proposition}
\begin{proof}
Call a normalized law \emph{perfect} if it has a zero-fugacity realization with weighted ports. We first show that (1) is equivalent to closedness of the perfect laws in every arity. Arity zero is immediate.

Use McQuillan's parity extension \cite[Lemma~26]{mcq}. For each old vertex $v$ add a triangle, joining one of its vertices to $v$ by an edge of weight $z_v$. Use the other two vertices as left and right endpoints. Link the right endpoint of each triangle to the left endpoint of the next, and put a new port at the last right endpoint. Give the triangle edges, links and new port weight one, retain the original edge and port weights, and set all fugacities to zero.

An old monomer selects its attachment edge. In each triangle an odd number of vertices must be covered from outside, leaving either two vertices or none to match internally. Starting with no incoming link, this rule determines each outgoing link and finally the new port, with a unique completion of unchanged weight. Conversely the attachment edges recover the monomers. The new order is four times the original. Since the total number of selected ports must be even, the added bit equals $|S|\bmod 2$ for old boundary $S$.

Thus if perfect laws are closed in every arity, extend a converging sequence by this same parity bit. Its limit is perfect, and summing out the bit realizes the old limit: delete the added port and add its weight to the fugacity at its vertex. Conversely, under (1) a limit of perfect laws has a weighted realization. It is supported on a single parity, since each perfect law is and the union of the two parity faces is closed. Extend the realization and fix the new bit to that parity. For zero, delete the port; for one, replace it by an edge of the same weight to a new zero-fugacity leaf. This gives the desired perfect realization.

Closedness of perfect laws implies (2) by normalizing the convergent Walsh transforms and restoring unit terminals and the raw scale as in Proposition~\ref{prop:zero}, now without an order bound. The zero and nullary cases were treated above.

For the converse, assume (2) and let perfect laws $q_j$ converge to $q$. Their inverse transforms need not be nonnegative. Choose $A$ with $q(A)>0$ and toggle the bits in $A$, obtaining
\[
 r_j(S)=q_j(S\mathbin{\triangle} A),\qquad r(S)=q(S\mathbin{\triangle} A).
\]
To toggle a port, replace it by an edge of the same weight to a new zero-fugacity vertex bearing a unit port. Exactly one of the edge and the new port is selected, interchanging the two slices.

Fix $0<s<c<r(\varnothing)$. Eventually $r_j(\varnothing)>c$. Multiplying each port weight by $s$ gives a raw signature proportional to $u_j$, where
\[
 u_j(S)=s^{|S|}r_j(S),\qquad \sum_{S\ne\varnothing}u_j(S)\le s<c.
\]
The inverse Walsh transform of $u_j$ is therefore strictly positive. The path construction and rescaling in Proposition~\ref{prop:zero} realize $u_j$ exactly with unit terminals, so its inverse transform belongs to $\mathcal M$. By (2) and continuity the limit also belongs to $\mathcal M$. Its transform $u(S)=s^{|S|}r(S)$ thus has a match-circuit implementation. Divide each port weight by $s$ and toggle the bits in $A$ again to realize $q$ as a perfect law.
\end{proof}

Ordinary closedness would suffice for the limit operation of \cite[Section~1.1]{bgjrz}. The reduction above does not furnish a fixed finite generating subset for the approximants, nor does finite generation impose a bound on the size of the formulas. The unrestricted $\omega$-clone question is not decided here.

\section{Further questions and verification}
\emph{Can order be bounded by arity?} For fixed $k$, is there a number $B(k)$ such that every realizable weighted law on $k$ labels has a realization on at most $B(k)$ vertices? By Corollary~\ref{cor:budget}, such a bound would imply closedness at that arity. A nonrealizable limit would disprove the bound, but a family of exact laws of unbounded minimum order would not by itself disprove closedness.

\emph{Which contractions are detectable?} When every vertex has a port, a nontrivial factor-critical part can obstruct closedness. With hidden vertices, a merger can be invisible: for example, with one label every Bernoulli law is already realizable on its original vertex. Can one characterize the placements for which every admissible quotient law is realizable on the original host? In this setting, what replaces the recovery criterion of Section~\ref{sec:recover}?

\subsection*{Scope of formal verification}
The Lean 4 supplement (\texttt{Vamos.PaperIV}) covers the fixed-host characterization, including the one-scale lift and its rate, the compactness and reconstruction results, the minimum edge formula, the sharp unit-port bounds and the Fourier results. For Corollary~\ref{cor:hard}, it proves the Hamiltonian criterion in both port conventions, the factor-critical graph reduction, a bounded certificate test and polynomial-time reductions. The NP-completeness conclusion uses the classical complexity of undirected Hamiltonian path \cite{gj} as an explicit external input. The supplement states the encodings and the precise hypotheses of this transfer. No finite search is a proof premise.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature,
programming, formalizing and reviewing the proofs in Lean, and drafting
and revising the manuscript. The author directed the work and takes
responsibility for the manuscript.


\begin{thebibliography}{99}
\raggedright
\bibitem{av} N. Anari and V. V. Vazirani, Matching is as easy as the decision problem, in the NC model, \href{https://arxiv.org/abs/1901.10387v5}{arXiv:1901.10387v5}, Section 3.3 and Section 6.1.
\bibitem{acdk} V. Arvind, S. Chakraborty, S. Datta and A. Khan, Fast exact algorithms via the Matrix Tree Theorem, \href{https://arxiv.org/abs/2512.08600v1}{arXiv:2512.08600v1}, pp. 12--13 and 18.
\bibitem{bg} M. Backens and L. A. Goldberg, Holant clones and the approximability of conservative Holant problems, \href{https://doi.org/10.1145/3381425}{ACM Transactions on Algorithms} 16(2) (2020), 1--55. Page reference to \href{https://arxiv.org/abs/1811.00817v2}{arXiv:1811.00817v2}.
\bibitem{ben} Y. Benchetrit and A. Seb\H{o}, Ear-decompositions and the complexity of the matching polytope, \href{https://arxiv.org/abs/1509.05586v1}{arXiv:1509.05586v1}, Theorem 3.1.
\bibitem{bgjrz} A. Bulatov, L. A. Goldberg, M. Jerrum, D. Richerby and S. \v{Z}ivn\'y, Functional clones and expressibility of partition functions, \href{https://doi.org/10.1016/j.tcs.2017.05.001}{Theoretical Computer Science} 687 (2017), 11--39. Locators refer to \href{https://arxiv.org/abs/1609.07377v2}{arXiv:1609.07377v2}.
\bibitem{cl} J.-Y. Cai and T. Liu, Counting perfect matchings and the eight-vertex model, \href{https://doi.org/10.4230/LIPIcs.ICALP.2020.23}{ICALP} (2020), 23:1--23:18.
\bibitem{ed} J. Edmonds, Maximum matching and a polyhedron with 0,1-vertices, \href{https://nvlpubs.nist.gov/nistpubs/jres/69B/jresv69Bn1-2p125_A1b.pdf}{J. Res. Nat. Bur. Standards B} 69B (1965), 125--130.
\bibitem{ercan} E. Ercan, The V\'amos matroid separates windability from matchings circuits, \href{https://doi.org/10.5281/zenodo.25476190}{Zenodo 25476190}, Lemma 4.2.
\bibitem{gj} M. R. Garey and D. S. Johnson, \emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}, W. H. Freeman, 1979, problem GT39.
\bibitem{gms} D. Geiger, C. Meek and B. Sturmfels, On the toric algebra of graphical models, \href{https://doi.org/10.1214/009053606000000263}{Ann. Statist.} 34 (2006), 1463--1492, Theorem 3.2 and Lemma A.2.
\bibitem{gtw} A. C. Giannopoulou, D. M. Thilikos and S. Wiederrecht, Excluding single-crossing matching minors in bipartite graphs, \href{https://arxiv.org/abs/2212.09348v1}{arXiv:2212.09348v1}, Section 6.1.
\bibitem{li} J. Li, Polynomial-size matching-mimicking networks, \href{https://doi.org/10.5281/zenodo.25444377}{Zenodo 25444377}, Lemma 7.2.
\bibitem{mcq} C. McQuillan, Approximating Holant problems by winding, \href{https://arxiv.org/abs/1301.2880v1}{arXiv:1301.2880v1}.
\bibitem{mo} I. Mengersen and J. Oeckermann, Ramsey sets for matchings, \href{https://combinatorialpress.com/article/ars/Volume%20056/volume-56-paper-4.pdf}{Ars Combinatoria} 56 (2000), 33--42, proof of Lemma 2.
\bibitem{post} A. Postnikov, Total positivity, Grassmannians, and networks, \href{https://arxiv.org/abs/math/0609764v1}{arXiv:math/0609764v1}.
\bibitem{psw} A. Postnikov, D. Speyer and L. Williams, Matching polytopes, toric geometry, and the totally non-negative Grassmannian, \href{https://arxiv.org/abs/0706.2501v3}{arXiv:0706.2501v3}.
\bibitem{pul} W. R. Pulleyblank, \emph{Faces of Matching Polyhedra}, PhD thesis, \href{https://uwspace.uwaterloo.ca/items/153cad57-cc00-4d17-b273-31a9e5dffce0}{University of Waterloo}, 1973, Sections 4.4 and 5.3.
\bibitem{rka} J. Rauh, T. Kahle and N. Ay, Support sets in exponential families and oriented matroid theory, \href{https://arxiv.org/abs/0906.5462v2}{arXiv:0906.5462v2}, Theorem 4.
\bibitem{svw} D. \v{S}tefankovi\v{c}, E. Vigoda and J. Wilmes, On counting perfect matchings in general graphs, \href{https://arxiv.org/abs/1712.07504v1}{arXiv:1712.07504v1}.
\bibitem{st} O. Svensson and J. Tarnawski, The matching problem in general graphs is in quasi-NC, \href{https://arxiv.org/abs/1704.01929v2}{arXiv:1704.01929v2}, proof of Lemma 4.3.
\bibitem{yeo2} J. Yeo, Approximation by matchings circuits: signed path certificates and the V\'amos distance, \href{https://doi.org/10.5281/zenodo.25506341}{Zenodo 25506341}.
\bibitem{yeo3} J. Yeo, The six-label threshold for pair laws of nonnegative matchings circuits, \href{https://doi.org/10.5281/zenodo.25807833}{Zenodo 25807833}.
\end{thebibliography}
\end{document}